\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=29mm,top=28mm,bottom=29mm]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Double Coset Bounds for Fusion Subcategories of Drinfeld Centers},pdfauthor={Xuxin Rao}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\rk}{\operatorname{rank}}
\renewcommand{\Vec}{\operatorname{Vec}}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\inte}{\mathrm{int}}
\newcommand{\one}{\mathbf 1}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\title[Double coset bounds for Drinfeld centers]{Double Coset Bounds for Fusion Subcategories of Drinfeld Centers}
\author{Xuxin Rao}
\date{December 7, 2026}
\begin{document}
\begin{abstract}
Let $\C$ be a fusion category over $\mathbb C$, let $\D\subseteq\C$ be a fusion subcategory, and let $F:\Z(\C)\to\C$ be the central forgetful functor. Write $h=\FP(\D)$ and let $q$ denote the number of $\D$--$\D$ double cosets of simple objects in $\C$. By combining the central induction operator with the regular-element double coset projection, we obtain the bound $\FP(F^{-1}(\D))\le qh^2$. An exact defect formula expresses the difference as a sum of squares of partial restriction dimensions. Equality holds precisely when $\D$ is the neutral component of a faithful group grading of $\C$. For the maximal integral fusion subcategory $\C_{\inte}$, this gives a characterization of weak integrality and explicit bounds for the rank and Frobenius--Perron dimension of $\Z(\C)_{\inte}$ in terms of the rank of $\C$ alone. No pivotal, spherical, braided or pseudo-unitary structure on $\C$ is assumed.
\end{abstract}
\maketitle

\section{Introduction}
The rank-finiteness problem asks whether there are only finitely many complex fusion categories of any prescribed rank, up to tensor equivalence. Ocneanu rigidity reduces the question to bounding the possible fusion rules; a rank-dependent upper bound on the Frobenius--Perron dimension would suffice \cite[Theorem 2.28]{ENO}. Rank-finiteness is known for braided fusion categories \cite{JMNR}, and for fusion categories of integral Frobenius--Perron dimension \cite[Proposition 8.38]{ENO}. For a general fusion category $\C$, its Drinfeld center $\Z(\C)$ is braided, but a bound for the rank of $\C$ does not, by itself, give a known bound for the rank of its center.

This paper studies a restricted version of that difficulty. Given a full fusion subcategory $\D\subseteq\C$, put
\[
 \E_{\D}=F^{-1}(\D)=\{Y\in\Z(\C):F(Y)\in\D\},
\]
where $F$ denotes the forgetful tensor functor. The inverse image is a full fusion subcategory of $\Z(\C)$. The defining condition requires the \emph{entire} underlying object to lie in $\D$.

For $X,X'\in\Irr(\C)$, say that they belong to the same $\D$--$\D$ double coset if $X'$ is a constituent of $V\otimes X\otimes W$ for some $V,W\in\D$. This is an equivalence relation, by rigidity and closure of $\D$ under tensor products. Its equivalence classes agree with the double cosets of Brugui\`eres and Burciu \cite[Section 2]{BB}. Write $q$ for their number.

\begin{theorem}[Main bound and equality criterion]\label{thm:main}
Let $\C$ be a fusion category of rank $r$, and let $\D\subseteq\C$ be a fusion subcategory of rank $t$ and Frobenius--Perron dimension $h$. Then
\begin{align}
 \FP(\E_{\D})&\le qh^2\le (r-t+1)h^2,\label{eq:main}\\
 \rk(\E_{\D})&\le rh.\label{eq:rank}
\end{align}
Equality in the first inequality of \eqref{eq:main} holds if and only if $\D$ is the neutral component of a faithful grading of $\C$ by a finite group. In that case $q$ is the order of the grading group and
\[
 \FP(\E_{\D})=h\FP(\C)=qh^2.
\]
\end{theorem}

The ingredients of the proof have different origins: the central induction formula is due to Etingof, Nikshych and Ostrik \cite[Proposition 5.4]{ENO}, and the double coset projection is part of the theory developed in \cite{BB}. The point of the argument here is to relate these operators through a trace identity, and to interpret the resulting difference of dimensions as a nonnegative sum attached to the restriction matrix. In the case of a faithfully graded category, the equality formula is also a consequence of the relative-center description of Gelaki, Naidu and Nikshych \cite{GNN}. The proofs below give the estimate and its converse directly in terms of central induction, without using sphericality or modular data.

\section{Regular elements and central induction}
Let $A=K_0(\C)\otimes_{\ZZ}\RR$ be the real Grothendieck algebra with distinguished basis $b_i=[X_i]$ indexed by the simple objects of $\C$. Write $d_i=\FP(X_i)$, and endow $A$ with the real inner product for which this basis is orthonormal. Equivalently, if $\tau$ extracts the coefficient of $\one$, then $\langle x,y\rangle=\tau(xy^*)$. Frobenius reciprocity implies
\[
 L_x^{\mathsf T}=L_{x^*},\qquad R_x^{\mathsf T}=R_{x^*},
\]
where $L_x$ and $R_x$ denote left and right multiplication on $A$ and $*$ is the linear extension of duality. In particular $\tau$ is a trace. Put $J=\{i:X_i\in\D\}$ and define the regular element of $\D$ by
\[
 w=\sum_{i\in J}d_i b_i,\qquad h=\sum_{i\in J}d_i^2.
\]
The regular-element identities $b_iw=wb_i=d_iw$ for $i\in J$ give $w^*=w$ and $w^2=hw$.

\begin{lemma}[Double coset projection]\label{lem:projection}
The operator $P=h^{-2}L_wR_w$ is an orthogonal projection of rank $q$. Consequently,
\begin{equation}\label{eq:traceP}
 \tr(L_wR_w)=qh^2.
\end{equation}
\end{lemma}
\begin{proof}
Since $w=w^*$ and $w^2=hw$, the operators $h^{-1}L_w$ and
$h^{-1}R_w$ are self-adjoint idempotents. Left and right
multiplication commute, so their product
\[
 P=h^{-2}L_wR_w
\]
is an orthogonal projection.

For simple objects $X_i,X_j$, the coefficient of $b_j$ in $wb_iw$
is
\[
 \sum_{V,W\in\Irr(\mathcal D)}
 \FP(V)\FP(W)[V\otimes X_i\otimes W:X_j].
\]
All weights are strictly positive. Hence this coefficient is positive
if and only if $X_i$ and $X_j$ lie in the same $\mathcal D$--$\mathcal D$
double coset. After ordering the basis by double cosets, $P$ is therefore
block diagonal, and every diagonal block is a strictly positive matrix.
Each block is a nonzero idempotent, so its spectral radius is $1$.
By Perron--Frobenius, the eigenvalue $1$ is simple on each block.
Thus each block contributes one dimension to the image of $P$, and
\[
 \operatorname{rank}(P)=q.
\]
Taking traces gives \eqref{eq:traceP}.
\end{proof}

Let $I$ be the left adjoint of $F:\Z(\C)\to\C$, and enumerate the simple objects of $\Z(\C)$ by $Y$. Set
\[
 T_{iY}=[F(Y):X_i],\qquad
 \mathsf S(x)=\sum_{a=1}^{r} b_axb_a^*.
\]
The central induction formula \cite[Proposition 5.4]{ENO} asserts that
\begin{equation}\label{eq:induction}
 FI(X)\cong\bigoplus_a X_a\otimes X\otimes X_a^*.
\end{equation}
Adjunction gives $[I(X_i):Y]=T_{iY}$. Hence, in the orthonormal basis of $A$,
\begin{equation}\label{eq:gram}
 \mathsf S=TT^{\mathsf T}.
\end{equation}
We use the same symbol for an operator and its matrix. Notice that \eqref{eq:gram} involves Frobenius--Perron dimensions and restriction multiplicities only; it is valid without a pivotal structure.

\begin{lemma}[Trace identity]\label{lem:trace}
For the regular element $w$ of $\D$,
\begin{equation}\label{eq:traceS}
 \langle w,\mathsf S(w)\rangle=\tr(L_wR_w)=qh^2.
\end{equation}
\end{lemma}
\begin{proof}
Using $w=w^*$, the adjoint relations
$L_w^{\mathsf T}=L_w$ and $R_w^{\mathsf T}=R_w$, and the fact that
$\tau$ is a trace, we obtain
\begin{align*}
 \langle w,\mathsf S(w)\rangle
 &=\sum_a\langle w,b_awb_a^*\rangle
 =\sum_a\langle wb_a,b_aw\rangle\\
 &=\sum_a\langle b_a,L_wR_wb_a\rangle
 =\tr(L_wR_w).
\end{align*}
The last quantity is $qh^2$ by Lemma~\ref{lem:projection}.
\end{proof}

\section{The defect formula and equality}
For each $Y\in\Irr(\Z(\C))$, define its partial restriction dimension along $\D$ by
\begin{equation}\label{eq:partial}
 a_Y=\sum_{i\in J}d_iT_{iY}.
\end{equation}
If $F(Y)\in\D$, then $a_Y=\FP(F(Y))=\FP(Y)$, since tensor functors between fusion categories preserve Frobenius--Perron dimensions. Moreover $a_Y\ge0$, with equality exactly when no constituent of $F(Y)$ belongs to $\D$.

\begin{proposition}[Exact defect formula]\label{prop:defect}
With the above notation,
\begin{equation}\label{eq:defect}
 qh^2-\FP(\E_{\D})
 =\sum_{\substack{Y\in\Irr(\Z(\C))\\F(Y)\notin\D}} a_Y^2.
\end{equation}
In particular, the first inequality of \eqref{eq:main} holds.
\end{proposition}
\begin{proof}
The definition of $a_Y$ says that the column vector $(a_Y)_Y$ is
$T^{\mathsf T}w$. Hence, by \eqref{eq:gram} and \eqref{eq:traceS},
\[
 \sum_Ya_Y^2
 =\|T^{\mathsf T}w\|_2^2
 =\langle w,TT^{\mathsf T}w\rangle
 =\langle w,\mathsf S(w)\rangle
 =qh^2.
\]
If $F(Y)\in\mathcal D$, then
\[
 a_Y=\FP(F(Y))=\FP(Y),
\]
and therefore the contribution of such a $Y$ is $\FP(Y)^2$.
Summing over these $Y$ gives $\FP(\E_{\mathcal D})$. Subtracting from
the preceding identity proves \eqref{eq:defect}.\end{proof}

The double coset containing the unit consists precisely of the $t$ simple objects of $\D$. All other double cosets are nonempty subsets of the remaining $r-t$ labels. Thus $q\le r-t+1$, giving the second inequality of \eqref{eq:main}.

\begin{proposition}[Equality and gradings]\label{prop:equality}
The following statements are equivalent:
\begin{enumerate}
 \item $\FP(\E_{\D})=qh^2$.
 \item For every simple $Y$ of $\Z(\C)$, either every simple constituent of $F(Y)$ belongs to $\D$, or none does.
 \item $X\otimes V\otimes X^*\in\D$ for every simple $X$ of $\C$ and every object $V$ of $\D$.
 \item $\D$ contains $\C_{\ad}$ and, under the universal grading of $\C$ by $U(\C)$, is the union of the components indexed by a normal subgroup $H\trianglelefteq U(\C)$.
 \item $\D$ is the neutral component of a faithful grading of $\C$ by a finite group.
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{eq:defect} and the strict positivity of the $d_i$, equality
in (1) holds if and only if, for every $Y$ with $F(Y)\notin\mathcal D$,
no constituent of $F(Y)$ belongs to $\mathcal D$. This is precisely (2).

Since $\mathsf S=TT^{\mathsf T}$, condition (2) is equivalent to
\[
 \mathsf S_{ij}=\sum_YT_{iY}T_{jY}=0
 \qquad(i\notin J,\ j\in J).
\]
All summands are nonnegative. By the induction formula, $\mathsf S_{ij}$
is the multiplicity of $X_i$ in
\[
 \bigoplus_a X_a\otimes X_j\otimes X_a^*.
\]
Thus the displayed vanishing is equivalent to
\[
 X_a\otimes X_j\otimes X_a^*\in\mathcal D
 \qquad(a\in\Irr(\mathcal C),\ j\in J).
\]
By additivity this is equivalent to (3).

Taking $V=\one$ in (3) shows that every constituent of $X\otimes X^*$
lies in $\mathcal D$, so $\mathcal C_{\ad}\subseteq\mathcal D$.
Write the universal grading as
\[
 \mathcal C=\bigoplus_{g\in U(\mathcal C)}\mathcal C_g,
 \qquad \mathcal C_e=\mathcal C_{\ad}.
\]
If $X,Y$ are simple objects of the same degree $g$ and $X\in\mathcal D$,
then $Y\otimes X^*$ has degree $e$ and hence belongs to
$\mathcal C_{\ad}\subseteq\mathcal D$. Since $Y$ is a constituent of
$(Y\otimes X^*)\otimes X$, we obtain $Y\in\mathcal D$.
Therefore $\mathcal D$ is a union of homogeneous components,
\[
 \mathcal D=\bigoplus_{h\in H}\mathcal C_h,
\]
for a subgroup $H\le U(\mathcal C)$.

Now let $g\in U(\mathcal C)$ and $h\in H$. Choose simple objects
$X\in\mathcal C_g$ and $V\in\mathcal C_h$. The object
$X\otimes V\otimes X^*$ is nonzero and homogeneous of degree
$ghg^{-1}$. By (3), it belongs to $\mathcal D$, so $ghg^{-1}\in H$.
Thus $H$ is normal. Conversely, if $H$ is normal, then conjugation by
an object of degree $g$ sends the $H$-supported subcategory to itself.
This proves (3)$\Longleftrightarrow$(4).

If (4) holds, coarsening the universal grading along
$U(\mathcal C)\twoheadrightarrow U(\mathcal C)/H$ gives a faithful grading
whose neutral component is $\mathcal D$. Conversely, in any faithful group
graded fusion category, conjugation by a homogeneous object preserves the
neutral component. Hence (5) implies (3), completing the proof.
\end{proof}

\begin{remark}\label{rem:graded}
In a faithful $G$-grading with neutral component $\D$, a double coset is exactly one homogeneous component. Indeed, objects in a given double coset have the same degree. If $X$ and $X'$ have the same degree, $X'\otimes X^*$ is neutral and $X'$ is a constituent of $(X'\otimes X^*)\otimes X$, so they belong to the same double coset. Thus $q=|G|$. Faithful grading components have equal FP dimension \cite[Proposition 8.20]{ENO}, whence $\FP(\C)=|G|h$. Proposition~\ref{prop:equality} now gives $\FP(\E_{\D})=|G|h^2$. This formula also follows from the known equivalence between the center of a graded fusion category and the equivariantization of its relative center \cite[Theorem 3.5 and Corollary 3.7]{GNN}.
\end{remark}

\section{A rank estimate for inverse images}
\begin{lemma}\label{lem:row}
For every simple $X_i\in\C$,
\begin{equation}\label{eq:row}
 \sum_{Y\in\Irr(\Z(\C))}T_{iY}^2\le r d_i^2.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:gram}, the left-hand side is $\mathsf S_{ii}$. Write
$N_{ij}^k=[X_i\otimes X_j:X_k]$, and let $L_i=L_{b_i}$ and
$R_i=R_{b_i}$. The induction formula and rigidity give
\[
 \mathsf S_{ii}=\sum_{a,k}N_{ai}^kN_{ia}^k
 =\langle L_i,R_i\rangle_{\mathrm F}.
\]
The FP-dimension vector $d=(d_a)_a$ is strictly positive and satisfies
\[
 L_id=d_i d,qquad R_id=d_i d.
\]
By Frobenius reciprocity, the same is true for the transposes:
\[
 L_i^{\mathsf T}d=d_i d,qquad R_i^{\mathsf T}d=d_i d.
\]
Consequently,
\[
 L_i^{\mathsf T}L_i d=d_i^2d,qquad
 R_i^{\mathsf T}R_i d=d_i^2d.
\]
These matrices are nonnegative, so Perron--Frobenius gives
\[
 \|L_i\|_{\mathrm{op}}=\|R_i\|_{\mathrm{op}}=d_i.
\]
Therefore
\[
 \mathsf S_{ii}
 \le\|L_i\|_{\mathrm F}\|R_i\|_{\mathrm F}
 \le r\|L_i\|_{\mathrm{op}}\|R_i\|_{\mathrm{op}}
 =rd_i^2.
\]
This proves \eqref{eq:row}.\end{proof}

For $Y\in\Irr(\E_{\D})$, the restriction is nonzero and supported on $J$, so $\sum_{i\in J}T_{iY}^2\ge1$. Summing and applying Lemma~\ref{lem:row} gives
\[
 \rk(\E_{\D})\le\sum_{i\in J}\sum_{Y\in\Irr(\E_{\D})}T_{iY}^2
 \le\sum_{i\in J}rd_i^2=rh.
\]
Together with Proposition~\ref{prop:defect}, Proposition~\ref{prop:equality} and Remark~\ref{rem:graded}, this completes the proof of Theorem~\ref{thm:main}.

\section{Integral parts of Drinfeld centers}
Let $\C_{\inte}$ denote the full additive subcategory generated by simple objects of integral FP dimension. We call $\C$ \emph{integral} if every simple object has integer FP dimension, and \emph{weakly integral} if $\FP(\C)$ is an integer.

\begin{lemma}[Integral support]\label{lem:integral}
An object of $\C$ has rational FP dimension if and only if every simple constituent has integer FP dimension. In particular $\C_{\inte}$ is a fusion subcategory, and
\begin{equation}\label{eq:inverseintegral}
 \Z(\C)_{\inte}=F^{-1}(\C_{\inte}).
\end{equation}
\end{lemma}
\begin{proof}
This is the rational-field instance of \cite[Lemma 1.1]{GS}. We give the short argument. Suppose $a=\sum_i n_i d_i\in\QQ$ with $n_i\in\ZZ_{\ge0}$. Take a normal closure of the field generated by the $d_i$. For every automorphism $\sigma$ of that field over $\QQ$, the number $\sigma(d_i)$ is an eigenvalue of the integral fusion matrix $L_i$; therefore $|\sigma(d_i)|\le d_i$. It follows that
\[
 a=\sum_i n_i\operatorname{Re}\sigma(d_i)
 \le\sum_i n_i|\sigma(d_i)|\le\sum_i n_i d_i=a.
\]
Equality throughout forces $\sigma(d_i)=d_i$ whenever $n_i>0$. Such $d_i$ are rational algebraic integers and hence integers. The converse is immediate. Tensor products of integral-dimensional simples have integer FP dimension, so this criterion shows that their constituents also have integer FP dimension. The unit and dual closure are immediate. Finally, $F$ preserves FP dimension, and the criterion applied to $F(Y)$ for each simple center object proves \eqref{eq:inverseintegral}.
\end{proof}

\begin{corollary}[Weak integrality from equality]\label{cor:weak}
Write $h=\FP(\C_{\inte})$, $t=\rk(\C_{\inte})$ and $q=\#(\C_{\inte}\backslash\C/\C_{\inte})$. Then
\begin{equation}\label{eq:weak}
 \FP(\Z(\C)_{\inte})=qh^2
 \quad\Longleftrightarrow\quad \C\text{ is weakly integral}.
\end{equation}
If $\C$ is weakly integral, then $\FP(\Z(\C)_{\inte})=h\FP(\C)$. If $\C$ is not weakly integral, then
\begin{equation}\label{eq:strict}
 \FP(\Z(\C)_{\inte})\le qh^2-1.
\end{equation}
\end{corollary}
\begin{proof}
Use \eqref{eq:inverseintegral} and Proposition~\ref{prop:equality}. Equality implies $\C_{\ad}\subseteq\C_{\inte}$, so $\C_{\ad}$ is integral. By the dimension formula for the universal grading, $\FP(\C)=|U(\C)|\FP(\C_{\ad})\in\ZZ$. Conversely, if $\C$ is weakly integral, the dimensional grading theorem of Gelaki and Nikshych \cite[Theorem 3.10]{GN} exhibits $\C_{\inte}$ as the neutral component of a faithful grading by an elementary abelian $2$-group. Equality follows. The remaining assertions follow from Remark~\ref{rem:graded} and the fact that both sides of the bound are integers in this case of $\D=\C_{\inte}$ (regardless of whether $\C$ is weakly integral).
\end{proof}

\begin{lemma}[Explicit integral dimension bound]\label{lem:egypt}
If $\D$ is a weakly integral fusion category of rank $t$, then
\begin{equation}\label{eq:egypt}
 \FP(\D)\le t^{2^{t-1}}.
\end{equation}
\end{lemma}
\begin{proof}
The proof of \cite[Proposition 8.38]{ENO} provides positive integers $a_1\le\cdots\le a_s$, with $s\le t$, such that $\sum_{j=1}^s1/a_j=1$ and one denominator equals $\FP(\D)$. Put $P_j=a_1\cdots a_j$, with $P_0=1$. Before removing the $j$-th term, the positive remainder is an integer multiple of $1/P_{j-1}$, so
\[
 \frac1{P_{j-1}}\le\sum_{k=j}^s\frac1{a_k}
 \le\frac{s-j+1}{a_j}\le\frac{t}{a_j}.
\]
It follows that $a_j\le tP_{j-1}$ and $P_j\le tP_{j-1}^2$. Inductively $P_j\le t^{2^j-1}$ and $a_j\le t^{2^{j-1}}$. The largest denominator bounds $\FP(\D)$, proving \eqref{eq:egypt}.
\end{proof}

\begin{theorem}[Uniform integral-center bounds]\label{thm:integral}
Let $\C$ be an arbitrary complex fusion category of rank $r$ and put $t=\rk(\C_{\inte})$. Then
\begin{align}
 \rk(\Z(\C)_{\inte})&\le r\,t^{2^{t-1}}\le r^{1+2^{r-1}},\label{eq:unifrank}\\
 \FP(\Z(\C)_{\inte})&\le(r-t+1)t^{2^t}\le r^{2^r}.\label{eq:unifdim}
\end{align}
Consequently, as $\C$ varies over fusion categories of a fixed rank, there are only finitely many tensor equivalence classes of the fusion categories $\Z(\C)_{\inte}$.
\end{theorem}
\begin{proof}
The category $\C_{\inte}$ is integral, of rank $t$. Combining Lemma~\ref{lem:egypt} with Theorem~\ref{thm:main} proves the first inequalities in \eqref{eq:unifrank} and \eqref{eq:unifdim}. For $t=r$, the second dimension inequality is equality between the numerical bounds. For $t<r$, we have
\[
 (r-t+1)t^{2^t}\le r^{1+2^t}\le r^{2^r}.
\]
The final assertion follows from Ocneanu rigidity and bounded fusion rules. In fact for a fusion category of bounded FP dimension all simple FP dimensions are at least $1$, so $N_{ij}^k\le d_id_j\le\FP(\C)$ (applied here to the integral center subcategory). Together with \eqref{eq:unifrank}, this leaves only finitely many possible fusion rings, and rigidity gives the claimed tensor finiteness. It does not assert finiteness of the ambient categories or of the embeddings of their integral center subcategories.
\end{proof}

\section{Examples and scope}
\begin{example}[Integral categories]
If $\C$ is integral, take $\D=\C$. Then $q=1$, $h=\FP(\C)$, and the center is integral by Lemma~\ref{lem:integral}. The familiar identity $\FP(\Z(\C))=\FP(\C)^2$ is the equality case of \eqref{eq:main}.
\end{example}
\begin{example}[Ising and Fibonacci]
An Ising category has simple FP dimensions $1,1,\sqrt{2}$. Its integral part has dimension $2$ and is the neutral component of a faithful $\ZZ/2\ZZ$-grading. Hence $q=2$ and $\FP(\Z(\C)_{\inte})=8$. In contrast, a Fibonacci category has two simple objects of dimensions $1$ and $\varphi=(1+\sqrt5)/2$, with $X\otimes X\cong\one\oplus X$. Its integral part is $\Vec$, and $q=2$. Since it is not weakly integral, \eqref{eq:strict} gives $\FP(\Z(\C)_{\inte})\le1$, and the unit gives equality with $1$. In particular the coefficient $q$ in \eqref{eq:main} cannot simply be replaced by $1$.
\end{example}
\begin{example}[Pointed categories and nonnormal subgroups]
Let $G$ be a finite group, $H\le G$, $\C=\Vec_G$ and $\D=\Vec_H$, with trivial associator. The double cosets are the ordinary group double cosets $H\backslash G/H$. The simple objects of $\Z(\Vec_G)$ are indexed by a conjugacy class $K$ with representative $g$ and an irreducible representation $\rho$ of $C_G(g)$; their FP dimensions are $|K|\dim(\rho)$, and the underlying graded object has support $K$. This description follows from the equivalent model of $G$-graded vector spaces with a conjugation-compatible $G$-action. Therefore the inverse image of $\Vec_H$ consists exactly of simples for classes $K\subseteq H$. Summing the squares of their dimensions gives
\[
 \FP(F^{-1}(\Vec_H))=|G|\,|\operatorname{core}_G(H)|,
 \qquad \operatorname{core}_G(H)=\bigcap_{g\in G}gHg^{-1},
\]
since the sum of the squares of the irreducible representation dimensions of $C_G(g)$ is $|C_G(g)|$ and the union of the classes contained in $H$ is $\operatorname{core}_G(H)$. For $G=S_3$ and $H$ generated by a transposition, $h=2$, $q=2$, and the core is trivial. The dimension is $6$, whereas the upper bound is $8$. Equality in the general pointed example is equivalent to normality of $H$, as in Proposition~\ref{prop:equality}.
\end{example}

\Needspace{9\baselineskip}
\section{Concluding remarks}
The estimates control the integral part of the center without any dimension bound for the ambient fusion category. They do not bound $\FP(\Z(\C))$ or the rank of the full center. In particular, Theorem~\ref{thm:integral} is a partial structural result related to rank-finiteness, rather than a solution of that problem. The defect identity \eqref{eq:defect} singles out the columns of the central restriction matrix which meet both a chosen subcategory and its complement. Understanding these mixed restriction columns, and the complementary nonintegral part of the center, is a natural further question.

\section*{Declaration of AI assistance}
GPT (OpenAI) and Claude Sonnet (Anthropic) were used to assist with literature searches and to explore and develop some of the proof ideas. GPT also assisted with checking the mathematical arguments and preparing the manuscript. Complete independent human verification is pending; the results should be read with this qualification.

\end{document}